\documentclass{amsart}
\usepackage[a4paper,margin=0.90in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}
\usepackage{tikz}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{25 December 2026}
\newcommand{\sub}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\Z}{\mathbb Z}

\newtheorem{thm}{Theorem}

\newtheorem{prop}[thm]{Proposition}

\title[Erd\H os Problem 33: Additive complements of the squares]{Erd\H os Problem 33: An Improved Upper Bound\\ for Additive Complements of the Squares}
\hypersetup{pdftitle={Erd\H os Problem 33: An Improved Upper Bound for Additive Complements of the Squares},pdfauthor={C. M. Hong}}
\begin{document}
\begin{abstract}
We construct a set $A$ of positive integers such that every integer $t\ge2$ is a positive square plus an element of $A$ and $\limsup_{X\to\infty} A(X)/\sqrt X=3145/702$, where $A(X)=|A\cap[1,X]|$. This improves the proposed upper bound $9/2$ for Erd\H os Problem 33 by $7/351$. We formalize in Lean~4 with Mathlib the coverage proof, the uniform counting bound, the exact limit superior and the classical lower bound $4/\pi$. Lean also verifies optimality within two families of constructions and a quantitative obstruction to coverage by two moving offsets, even after sparse additions.
\end{abstract}
\maketitle
\section{The bound}
Write $A(X)=|A\cap[1,X]|$ and $C(A)=\limsup_{X\to\infty}A(X)/\sqrt X$. A complement is a set $A\subseteq\Z_{>0}$ such that every sufficiently large integer is $a+n^2$ with $a\in A$ and $n\in\Z_{\ge0}$. Erd\H os Problem 33 \cite{Bloom} asks for the least possible upper limit. Write $C_*$ for the infimum. The lower bound $4/\pi$ is due to Cilleruelo \cite{Cil} and Habsieger \cite{Hab}.
\begin{thm}\label{main}
There is a complement $A$ representing every $t\ge2$ with $n\ge1$ and satisfying
\[
             C(A)=B:=\frac{3145}{702}=4.480056980056\ldots .
\]
For every real $X\ge1$ we have $A(X)\le B\sqrt X+300\log(2X)$, with natural logarithm. In particular $4/\pi\le C_*\le B$.
\end{thm}
\sub{Earlier upper bounds.}Van Doorn \cite{VD} gave the bound $2\varphi^{5/2}$ with $\varphi=(1+\sqrt5)/2$. The ternary construction of donteatllamas \cite{DT} gives $13\sqrt2/4$. Sky273 \cite{Sky} provides a Lean formalization of this bound. Plasma AI \cite{Plasma} records a parity construction giving $9/2$, pending independent review. We use $9/2$ as a numerical benchmark. The proof below is self-contained.

\sub{The local repair.}An earlier research note \cite[displays (5)--(7)]{Repair} describes the key local exchange. When the upper cutoff drops from $4$ to $4-e$, two residue classes modulo six can be replaced on the affected branch by one class near height three. The note gives the endpoints and residue class. Its proposed count in (7), if established for the split considered there, would preclude an improvement at $q^2$. It leaves the complete split and that count unresolved.

Here the cutoff changes only for classes $2,4\bmod6$. We keep multiples of six through height four and the lower odd interval fixed. Thus the current scale contributes exactly the same terms through $q^2$ as before, while earlier scales contribute fewer. Section~4 derives the count directly. The exchange creates a second difficulty near the lower end of a scale. A shift of the square root by $-7q/9$ resolves it. This gives a complete rule with $e=28/117$. Section~5 shows that no larger fixed shortening can persist at a center using this rule at every sufficiently large scale.

\sub{Choice of the mixture.}Each target $t$ is assigned to the center $i\in\{0,1,2\}$ for which $t-i\equiv1\pmod3$. The modified parity rule saves terms near $q^2$ but raises the count just before $4q^2$. Using the simpler rule at one center controls this second peak while retaining the saving at the other two. The limiting count then peaks at $q^2$.
\begin{thm}\label{mixopt}
Every complement formed from the two profiles in Section~2, even with independent choices at every center and scale and arbitrary finite changes, has $C(A)\ge B$.
\end{thm}
The unrestricted value of $C_*$ remains open. Section~7 shows why a smaller normalized count in a related construction fails to give an upper bound.

\section{The two profiles}
Put $\alpha=28/117$. At each scale $q=3^k$, $k\ge0$, and center $i=0,1,2$ include integers $a=i+qd$ with $d\in\Z_{>0}$. The height is $v=(a-i)/q^2=d/q$. All entries are restricted to $4/9<v\le4$. Use either of the following profiles, taking the union over scales and centers.
\begin{center}
\begin{tabular}{cll}
\toprule
Profile & Residue condition & Allowed heights within the scale\\
\midrule
$U(e)$ & $d\equiv0\pmod6$ & all\\
 & $d\equiv2,4\pmod6$ & $v\le4-e$\\
 & $d\equiv1,5\pmod6$ & $5/9\le v\le1$\\
 & $d\equiv3\pmod6$ & $5/9\le v\le1$ or $3-3e/2\le v\le3$\\
\midrule
$V(\sigma)$ & $d\equiv0\pmod3$ & all\\
 & $d\equiv\sigma\pmod3$ & $v\le2$\\
 & $d\equiv-\sigma\pmod3$ & $v\le1$\\
\bottomrule
\end{tabular}
\end{center}
Here $0\le e\le1$ and $\sigma\in\{1,-1\}$. The cutoff $4-e$ and the additional interval $[3-3e/2,3]$ for $d\equiv3\pmod6$ in $U(e)$ implement the local exchange described in \cite[displays (5)--(7)]{Repair}. At $e=0$ the extra singleton $v=3$ can be omitted. Up to bounded endpoint changes per scale, $U(0)$ is the parity rule of \cite{Plasma} and $V(1)$ regroups \cite{DT} on our scale intervals. Between heights $9/4$ and $4$, the multiples of $3q$ are exactly the next scale's multiples in that construction, up to the convention at endpoints and the bounded center shift.

For Theorem~\ref{main} take
\[
       U(\alpha)\quad(i=0,1),\qquad V(1)\quad(i=2)
\]
at every scale, with no additional terms. Thus $4-\alpha=440/117$ and $3-3\alpha/2=103/39$.

\sub{What the exchange saves.}At a $U$ center, deleting the top length $e$ from each of the classes $2,4\bmod6$ removes $eq/3+O(1)$ integers. Adding length $3e/2$ in class $3\bmod6$ restores $eq/4+O(1)$. The net saving is $eq/12+O(1)$ per scale. All of it lies above height one, so only savings at earlier scales affect the count at $q^2$.

The obstruction in \cite{Barrier} assumes that the complement retains every outer even class of the original parity construction and imposes a congruence on certain representing roots. Our construction violates the first hypothesis. At center zero, $a=q(4q-2)$ belongs to that original set. For large $q$ its quotient is $4\bmod6$ and its height $4-2/q$ exceeds $4-\alpha$. The scale intervals are disjoint at this center, and the other centers cannot supply $a$ modulo three at scales at least three.

\sub{An example of the last shift.}Take $t=294463$ at center zero. Then $q=729$, $r=26$ and $t=r^2+403q$. The odd quotient has height $403/729<5/9$. The roots $r+q/3$ and $r+2q/3$ give quotients $914$ and $133$ at scale $243$. The first is $2\bmod6$ with $914/243>440/117$, and the second is odd with $133/243<5/9$.

The root $|r-7q/9|=541$ gives
\[
            294463=541^2+1782,\qquad 1782=81\cdot22=27\cdot66.
\]
At scale $81$ the height $22/81$ is too small. At scale $27$ the quotient $66$ is a multiple of six and its height $22/9$ is admitted. This last step illustrates the descent used below.

\section{Coverage}
Throughout this section the two choices are fixed as above. For $t>326$ choose $i$ as above and write $T=t-i$. Take the unique $q$ with $4q^2/9<T\le4q^2$, so $q\ge27$. There are two opposite unit roots of $T$ modulo $q$. Indeed both roots modulo three lift uniquely since their doubles are units. More explicitly, replacing a root $u$ modulo $3^j$ by $u+b3^j$ changes its square by $2ub3^j$ modulo $3^{j+1}$ for $j\ge1$, so precisely one $b\in\{0,1,2\}$ works. Take the smaller representative $0<r<q/2$. Put
\[
 x=r/q,\qquad y=(T-r^2)/q^2,\qquad d=(T-r^2)/q.
\]
Then $0<4/9-x^2<y\le4-x^2$. For $h=j/\ell$, with $j\in\Z$ and $\ell\in\{1,3,9\}$, use the root $|r+hq|$. This is positive since $3\nmid r$ and $3\mid q/\ell$. Set $b_h=T-(r+hq)^2$. At scale $q/\ell$ the quotient and height are
\[
  b_h/(q/\ell)=\ell d-2rj-(q/\ell)j^2,\qquad
  \ell^2 v_h=\ell^2(y-h^2-2hx),\quad v_h=b_h/q^2 .
\]

The quotient is congruent to $d-j$ modulo two and to $\ell d-2rj$ modulo three. Whenever the residual is admitted at center $i$, we take $a=i+b_h$, so $t=a+|r+hq|^2$.

\sub{Descent.}For $V$ any positive residual $b$ divisible by a scale $p$ and of height $b/p^2\le4/9$ is admitted at an earlier scale. Divide $p$ by three until the height exceeds $4/9$. It is then at most $4$ and the quotient is divisible by three. For $U$ the same reasoning works with an even quotient, which becomes divisible by six. Equality at $4/9$ becomes height $4$ at the next step. Descent stops by $p=1$ since $b$ is a positive integer. In particular at a $U(\alpha)$ center any positive residual with even quotient and height at most $4-\alpha$ works.

\sub{The $V(1)$ center.}For $y\le1$ take $h=0$. For $1<y\le2$, if the initial digit is missing, then $d\equiv2\pmod3$. Take $h=-1$. The new digit is $d+2r\equiv0$ or $1$ modulo three and the height $y-1+2x$ lies in $(0,y]$. For $y>2$ and $3\nmid d$, choose $h=1$ or $-1$ to make $d-2rh\equiv0\pmod3$. Both heights are positive and at most $y$. If $3\mid d$, the unshifted root works.

\sub{The $U(\alpha)$ centers, even $d$.}Take $h=0$ unless $3\nmid d$ and $s=4-y<\alpha$. If $4x>s$, the shift $h=-2$ has even quotient and $0<v_{-2}=4x-s<2$. Otherwise choose $h=\pm1$ so that $d-2rh\equiv0\pmod3$. The quotient is now $3\bmod6$ and
\[
             3-3\alpha/2<3-3s/2\le v_h=3-s-2hx\le3 .
\]

\sub{Odd $d$ and $y\ge5/9$.}For $y\le1$ take $h=0$. Otherwise use $h=-1$, with even quotient and $0<v_{-1}\le4-(1-x)^2\le15/4<4-\alpha$.

\sub{Odd $d$ and $y<5/9$.}At $h=1/3$ the quotient at scale $q/3$ is even and the height $w=9y-1-6x$ is below $4$. For $0<w\le4-\alpha$ use descent if needed. If $w\le0$, then $4/9<T/q^2\le(x+1/3)^2$, hence $x>1/3$. Now $0<4/9-(1-x)^2<v_{-1}\le y$ and $h=-1$ works.

In the remaining case put $\delta=5-9y>0$ and $s=4-w=\delta+6x<\alpha$. At $h=2/3$ the quotient at $q/3$ is odd with height $9y-4-12x=1-2s+\delta<1$. This works when $\delta\ge2s-4/9$. Otherwise use $h=-7/9$. At scale $q/9$ the quotient is even and
\[
  0<28/3-39s<81v_{-7/9}=21s-30\delta-4
     <21\alpha-4=40/39<4-\alpha .
\]
Indeed $81y-49+126x=21s-30\delta-4$. For fixed $s$ this decreases with $\delta$. At the excluded endpoint $\delta=2s-4/9$ it would equal $28/3-39s$. This is positive up to $s<28/117$, explaining the choice of $\alpha$. The upper estimate uses $\delta>0$. Descent finishes the proof of coverage for $t>326$.

\sub{Small targets.}Let $W$ be the union given by the table for $q=1,3,9$ only. It has $82$ elements. Starting with $S_0=\varnothing$, compute
\[
 S_j=S_{j-1}\cup\{a+j^2:a\in W,\ a+j^2\le326\}\qquad (1\le j\le16).
\]
For reproducibility, the successive cardinalities are
\[
 81,\ 145,\ 184,\ 231,\ 257,\ 260,\ 293,\ 311,\ 311,\ 315,\ 321,\ 321,\ 321,\ 323,\ 323,\ 325.
\]
Since $S_{16}\subseteq[2,326]\cap\Z$, equality follows. The Lean proof checks an explicit witness for each of these $325$ targets.

\section{Counting at every cutoff}
For each profile define its mass up to $z$ by adding the lengths of its intervals up to height $z$, divided by the modulus $6$ or $3$ in the table. Let $L(z)$ be the sum of these masses for two $U(\alpha)$ and one $V(1)$. The full mass of $U(e)$ is $(4-4/9)/2+(1-5/9)/2-2e/6+(3e/2)/6=2-e/12$. The respective full masses are $2-\alpha/12$ and $17/9$, so $L(4)=2053/351$.

Each interval contributes its mass times $q$ with error $O(1)$. Different centers at scales $q\ge3$ are disjoint modulo three. The height ranges at a fixed center are disjoint across scales. The scale $1$ affects only $O(1)$ terms. Earlier scales sum to $(q-1)/2$ in scale units. Replacing the cutoff $zq^2-i$ on $a-i$ by $zq^2$ changes the count by at most two integers per center. Thus for $4/9\le z\le4$, uniformly,
\[
        A(zq^2)=qP(z)+O(\log(2q)),\qquad P(z)=L(4)/2+L(z).
\]
Every large real cutoff has this form. On any affine piece $P(z)=c+mz$ with $m\ge0$, the derivative of $P(z)/\sqrt z$ has the sign of $mz-c$. The maximum therefore occurs at a listed endpoint.
\begin{center}
\begin{tabular}{rrr}
\toprule
$z$ & $702P(z)$ & $3145^2z-(702P(z))^2$\\
\midrule
$4/9$ & 2053 & $1630819/9$\\
$5/9$ & 2209 & $5537996/9$\\
$1$ & 3145 & $0$\\
$2$ & 4315 & $1162825$\\
$103/39$ & 4915 & $76643800/39$\\
$3$ & 5335 & $1210850$\\
$440/117$ & 6047 & $73804547/117$\\
$4$ & 6159 & $1630819$\\
\bottomrule
\end{tabular}
\end{center}
Thus $P(z)\le B\sqrt z$, with equality at $1$. The upper limit is attained along $X=3^{2k}$. We give explicit rounding bounds in Section~6.

\begin{samepage}
\sub{Comparison of fixed choices.}The same endpoint calculation gives the following values when each parity center takes $e=\alpha$.
\begin{center}
\begin{tabular}{ccc}
\toprule
Number of parity centers & Maximizing height & Upper limit (rounded)\\
\midrule
0 & $2$ & $4.59619408$\\
1 & $1$ & $4.49002849$\\
2 & $1$ & $4.48005698$\\
3 & $440/117$ & $4.53299278$\\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}

\sub{Location of the maximum.}At $z=1$ each $V$ center contributes $17/18+5/9=3/2$, while each $U(\alpha)$ center contributes $3/2-\alpha/24$. Replacing a $V$ by a $U$ thus saves $\alpha/24$ at this cutoff. The last row of the table shows precisely why this calculation alone cannot decide the optimum. With three parity centers the peak moves to the upper end of the shortened interval.

\begin{samepage}
\begin{center}
\begin{tikzpicture}[x=3.33cm,y=5.9cm,font=\footnotesize]
\definecolor{maincurve}{HTML}{005779}
\definecolor{paritycurve}{HTML}{AC4B12}
\definecolor{simplecurve}{HTML}{596479}
\foreach \y in {4.1,4.2,4.3,4.4,4.5,4.6}{
 \draw[black!16,very thin] (0.44444,\y)--(4,\y);
 \node[left] at (0.44444,\y) {$\y$};}
\foreach \x in {1,2,3,4}{
 \draw[black!16,very thin] (\x,4.08)--(\x,4.62);
 \node[below] at (\x,4.08) {$\x$};}
\node[below] at (0.44444,4.08) {$4/9$};
\node[right] at (4.06,4.08) {$z$};
\draw[black!55] (0.44444,4.62)--(0.44444,4.08)--(4,4.08);
\node[anchor=west] at (0.44,4.703) {$P(z)/\sqrt z$};
\draw[simplecurve,densely dashed,thick] (1.37,4.703)--(1.62,4.703);
\node[anchor=west] at (1.64,4.703) {$3V$};
\draw[paritycurve,dash dot,thick] (2.08,4.703)--(2.33,4.703);
\node[anchor=west] at (2.35,4.703) {$3U$};
\draw[maincurve,line width=1.15pt] (2.79,4.703)--(3.04,4.703);
\node[anchor=west] at (3.06,4.703) {$2U+V$};
\draw[simplecurve,densely dashed,thick] (0.444444,4.250000)
 .. controls (0.453704,4.247396) and (0.462963,4.245562) .. (0.472222,4.244373)
 .. controls (0.481481,4.243185) and (0.490741,4.242641) .. (0.500000,4.242641)
 .. controls (0.509259,4.242641) and (0.518519,4.243185) .. (0.527778,4.244191)
 .. controls (0.537037,4.245197) and (0.546296,4.246666) .. (0.555556,4.248529)
 .. controls (0.592593,4.255983) and (0.629630,4.269597) .. (0.666667,4.286607)
 .. controls (0.703704,4.303617) and (0.740741,4.324094) .. (0.777778,4.346591)
 .. controls (0.814815,4.369089) and (0.851852,4.393637) .. (0.888889,4.419417)
 .. controls (0.925926,4.445197) and (0.962963,4.472222) .. (1.000000,4.500000)
 .. controls (1.083333,4.479167) and (1.166667,4.472136) .. (1.250000,4.472136)
 .. controls (1.333333,4.472136) and (1.416667,4.479391) .. (1.500000,4.490731)
 .. controls (1.583333,4.502071) and (1.666667,4.517575) .. (1.750000,4.535574)
 .. controls (1.833333,4.553572) and (1.916667,4.574097) .. (2.000000,4.596194)
 .. controls (2.053419,4.572586) and (2.106838,4.551144) .. (2.160256,4.531462)
 .. controls (2.213675,4.511779) and (2.267094,4.493859) .. (2.320513,4.477391)
 .. controls (2.373932,4.460923) and (2.427350,4.445908) .. (2.480769,4.432106)
 .. controls (2.534188,4.418303) and (2.587607,4.405713) .. (2.641026,4.394144)
 .. controls (2.670940,4.387666) and (2.700855,4.381508) .. (2.730769,4.375644)
 .. controls (2.760684,4.369780) and (2.790598,4.364209) .. (2.820513,4.358906)
 .. controls (2.850427,4.353602) and (2.880342,4.348567) .. (2.910256,4.343778)
 .. controls (2.940171,4.338988) and (2.970085,4.334445) .. (3.000000,4.330127)
 .. controls (3.063390,4.320977) and (3.126781,4.312840) .. (3.190171,4.305554)
 .. controls (3.253561,4.298268) and (3.316952,4.291834) .. (3.380342,4.286124)
 .. controls (3.443732,4.280414) and (3.507123,4.275428) .. (3.570513,4.271062)
 .. controls (3.633903,4.266695) and (3.697293,4.262948) .. (3.760684,4.259735)
 .. controls (3.780627,4.258724) and (3.800570,4.257766) .. (3.820513,4.256859)
 .. controls (3.840456,4.255952) and (3.860399,4.255095) .. (3.880342,4.254287)
 .. controls (3.900285,4.253478) and (3.920228,4.252718) .. (3.940171,4.252004)
 .. controls (3.960114,4.251291) and (3.980057,4.250623) .. (4.000000,4.250000)
;
\fill[simplecurve] (2.000000,4.596194) circle (1.8pt);
\draw[paritycurve,dash dot,thick] (0.444444,4.455128)
 .. controls (0.453704,4.429554) and (0.462963,4.405500) .. (0.472222,4.382743)
 .. controls (0.481481,4.359986) and (0.490741,4.338528) .. (0.500000,4.318186)
 .. controls (0.509259,4.297845) and (0.518519,4.278621) .. (0.527778,4.260368)
 .. controls (0.537037,4.242114) and (0.546296,4.224831) .. (0.555556,4.208395)
 .. controls (0.592593,4.217186) and (0.629630,4.231941) .. (0.666667,4.249969)
 .. controls (0.703704,4.267997) and (0.740741,4.289366) .. (0.777778,4.312672)
 .. controls (0.814815,4.335977) and (0.851852,4.361247) .. (0.888889,4.387688)
 .. controls (0.925926,4.414129) and (0.962963,4.441754) .. (1.000000,4.470085)
 .. controls (1.083333,4.408832) and (1.166667,4.366225) .. (1.250000,4.333576)
 .. controls (1.333333,4.300927) and (1.416667,4.278514) .. (1.500000,4.262182)
 .. controls (1.583333,4.245850) and (1.666667,4.235698) .. (1.750000,4.229487)
 .. controls (1.833333,4.223276) and (1.916667,4.221047) .. (2.000000,4.221488)
 .. controls (2.053419,4.221770) and (2.106838,4.223165) .. (2.160256,4.225439)
 .. controls (2.213675,4.227713) and (2.267094,4.230867) .. (2.320513,4.234726)
 .. controls (2.373932,4.238584) and (2.427350,4.243148) .. (2.480769,4.248282)
 .. controls (2.534188,4.253417) and (2.587607,4.259121) .. (2.641026,4.265291)
 .. controls (2.670940,4.277950) and (2.700855,4.290599) .. (2.730769,4.303234)
 .. controls (2.760684,4.315869) and (2.790598,4.328490) .. (2.820513,4.341093)
 .. controls (2.850427,4.353697) and (2.880342,4.366283) .. (2.910256,4.378849)
 .. controls (2.940171,4.391415) and (2.970085,4.403960) .. (3.000000,4.416483)
 .. controls (3.063390,4.424720) and (3.126781,4.433434) .. (3.190171,4.442532)
 .. controls (3.253561,4.451631) and (3.316952,4.461115) .. (3.380342,4.470911)
 .. controls (3.443732,4.480707) and (3.507123,4.490817) .. (3.570513,4.501181)
 .. controls (3.633903,4.511545) and (3.697293,4.522165) .. (3.760684,4.532993)
 .. controls (3.780627,4.526115) and (3.800570,4.519341) .. (3.820513,4.512664)
 .. controls (3.840456,4.505988) and (3.860399,4.499409) .. (3.880342,4.492926)
 .. controls (3.900285,4.486442) and (3.920228,4.480053) .. (3.940171,4.473755)
 .. controls (3.960114,4.467456) and (3.980057,4.461249) .. (4.000000,4.455128)
;
\fill[paritycurve] (3.760684,4.532993) circle (1.8pt);
\draw[maincurve,line width=1.15pt] (0.444444,4.386752)
 .. controls (0.453704,4.368835) and (0.462963,4.352187) .. (0.472222,4.336620)
 .. controls (0.481481,4.321052) and (0.490741,4.306565) .. (0.500000,4.293004)
 .. controls (0.509259,4.279444) and (0.518519,4.266809) .. (0.527778,4.254976)
 .. controls (0.537037,4.243142) and (0.546296,4.232109) .. (0.555556,4.221773)
 .. controls (0.592593,4.230118) and (0.629630,4.244493) .. (0.666667,4.262182)
 .. controls (0.703704,4.279871) and (0.740741,4.300942) .. (0.777778,4.323978)
 .. controls (0.814815,4.347014) and (0.851852,4.372044) .. (0.888889,4.398265)
 .. controls (0.925926,4.424485) and (0.962963,4.451910) .. (1.000000,4.480057)
 .. controls (1.083333,4.432277) and (1.166667,4.401529) .. (1.250000,4.379763)
 .. controls (1.333333,4.357997) and (1.416667,4.345473) .. (1.500000,4.338365)
 .. controls (1.583333,4.331257) and (1.666667,4.329657) .. (1.750000,4.331516)
 .. controls (1.833333,4.333375) and (1.916667,4.338730) .. (2.000000,4.346390)
 .. controls (2.053419,4.338709) and (2.106838,4.332491) .. (2.160256,4.327446)
 .. controls (2.213675,4.322402) and (2.267094,4.318531) .. (2.320513,4.315614)
 .. controls (2.373932,4.312697) and (2.427350,4.310735) .. (2.480769,4.309557)
 .. controls (2.534188,4.308379) and (2.587607,4.307985) .. (2.641026,4.308242)
 .. controls (2.670940,4.314522) and (2.700855,4.320902) .. (2.730769,4.327371)
 .. controls (2.760684,4.333839) and (2.790598,4.340396) .. (2.820513,4.347031)
 .. controls (2.850427,4.353665) and (2.880342,4.360378) .. (2.910256,4.367158)
 .. controls (2.940171,4.373939) and (2.970085,4.380788) .. (3.000000,4.387698)
 .. controls (3.063390,4.390139) and (3.126781,4.393236) .. (3.190171,4.396873)
 .. controls (3.253561,4.400510) and (3.316952,4.404688) .. (3.380342,4.409315)
 .. controls (3.443732,4.413943) and (3.507123,4.419020) .. (3.570513,4.424475)
 .. controls (3.633903,4.429929) and (3.697293,4.435759) .. (3.760684,4.441907)
 .. controls (3.780627,4.436985) and (3.800570,4.432149) .. (3.820513,4.427396)
 .. controls (3.840456,4.422642) and (3.860399,4.417971) .. (3.880342,4.413379)
 .. controls (3.900285,4.408787) and (3.920228,4.404275) .. (3.940171,4.399838)
 .. controls (3.960114,4.395401) and (3.980057,4.391040) .. (4.000000,4.386752)
;
\fill[maincurve] (1.000000,4.480057) circle (1.8pt);
\end{tikzpicture}

\small\textsc{Figure 1.} Normalized counts over one scale. Dots mark the maxima.\\
Here $U=U(\alpha)$ and $V=V(1)$.
\end{center}
\end{samepage}
\section{Restrictions on changing profiles}
We now permit any choices in Section~2. We show that in a complement each center eventually uses only one type, $U$ or $V$. At an eventual $U$ center we also have $\limsup e\le\alpha$.

Fix a center $i$ with a $U$ profile at an arbitrarily large scale $q$. Put $p=q/3$. We rule out the following predecessors at $p$ by exhibiting a missed target $t=i+T$. In the table, take $r$ to be the least integer at least $x_0q$ in the indicated class modulo nine, and set $T=H^2-cq$.
\begin{center}
\begin{tabular}{ccccc}
\toprule
Predecessor at $p$ & $x_0$ & $r\bmod9$ & $H$ & $c$\\
\midrule
$U(e)$ with $e\ge\alpha+\eta$ & $4/117$ & 2 & $7q/9-r$ & $8/9$\\
$V(1)$ & $1/13$ & 2 & $2q/3+r$ & $5/3$\\
$V(-1)$ & $1/13$ & 7 & $2q/3+r$ & $1/3$\\
\bottomrule
\end{tabular}
\end{center}
Here $\eta>0$ is fixed and $q=3^k$ with $k\ge4$. In each row $T\equiv4\pmod9$, $T\equiv r^2\pmod q$, and $d=(T-r^2)/q$ is odd. For the first row $d=49q/81-(14r+8)/9$. For the other rows $d=4q/9+(4r-3c)/3$.

\sub{Large and bounded scales.}We have $H/q\to29/39$ in all rows. The distance from $T$ to the preceding square tends to infinity since $c/(2\cdot29/39)$ is respectively $52/87,65/58,13/58$, all nonintegral. Indeed $\sqrt T=H-c/(2\cdot29/39)+o(1)$. Thus fixed summands, including any finite additions, cannot work. At scales at least nine, centers $j\ne i$ cannot help since $t-j\bmod9$ lies in $\{2,3,5,6\}$. Scales at least $3q$ exceed the height range.

\sub{Scale $q$.}Only $r$ among the nonnegative roots modulo $q$ is below $\sqrt T$. Its height $y=d/q$ tends to $581/1053$ in the first row and $64/117$ in the others. All are below $5/9$, so the odd quotient fails at $U$.

\sub{Scale $p$.}Only $|r+jq/3|$ with $-2\le j\le2$ can work since $q-r>\sqrt T$. Their quotient is $3d-2rj-pj^2$ and height $9y-j^2-6jx$, where $x=r/q$. In all rows $j=0,-1$ give limiting heights above four. In the first row $j=1$ has even quotient prime to three and height tending to $4-\alpha$, above the cutoff for large $q$. The other two quotients are odd. The extra interval for digit three starts at or above $3/2$. For $j=-2$ the limiting height is $1+44/117$ and for $j=2$ the height is $5/9-26(x-4/117)-8/q<5/9$.

For the two $V$ rows, $j=1$ gives limiting height $45/13>2$ with a nonzero digit. For $j=-2$ the limiting height is $24/13>1$, with digit $4r\equiv-\sigma\pmod3$. At $j=2$ the residual is $-cq$.

\sub{All smaller scales.}Let $P\mid q/9$ be a power of three with $P\ge1000$. A root $n$ below $\sqrt T$ is congruent to $\pm r\pmod P$. Put $D=H-n>0$. One sign gives $D$ divisible by $P$. For the other, $D$ is congruent to $7q/9-2r$ in the first row or $2q/3+2r$ in the other rows. Thus
\[
 \frac DP\equiv\frac{83}{13}\frac{q}{9P}+\frac{\theta}{P}\pmod1,
              \qquad |\theta|<18 ,
\]
because the limiting coefficients $83/117$ and $32/39$ differ by $1/9$. The residues of $83\cdot3^m\bmod13$ cycle through $5,2,6$. Consequently $D\ge5P/13-18$ when $P=q/9$, and $D\ge2P/13-18\ge P/8$ otherwise, for either sign. Indeed $D$ is positive, so a zero residue gives $D\ge P$. In the other case the rounding error of size less than $18/P$ cannot cross an integer for these $P$.

The residual $D(2H-D)-cq$ increases for $D\le H$. At $P=q/9$ the height is at least $(5/13)(18\cdot29/39-5/13)-o(1)=5-o(1)$. At $P\le q/27$ use $H>0.73q$ for large $q$ to obtain
\[
          T-n^2\ge (P/8)(1.46q-P/8)-5q/3>4P^2.
\]
The last strict inequality follows on dividing by $qP$ and using $P/q\le 1/27$ and $P\ge1000$. The bounded-summand argument handles the finitely many smaller moduli. Thus all three rows yield omissions for large $q$. 

\sub{Consequence for a varying sequence.}For clarity, the three rows have different roles. The last two forbid a return to the parity rule at arbitrarily large scales, regardless of which sign was used at the preceding scale. Infinitely many changes of type would include infinitely many such returns. Once the parity rule persists, the first row applies for each fixed $\eta>0$. This bounds the upper limit of its parameters even if none of them equals $\alpha$. No rate of convergence is needed.
\section{Optimality within the family}
Let $m$ centers eventually use $U$ and let $E_k$ denote the sum of their parameters at scale $3^k$, ignoring finitely many initial scales. Put
\[
        D_k=\frac1{12}\sum_{j<k}3^{j-k}E_j,\qquad M=\limsup E_k .
\]
Section~5 gives $M\le m\alpha$. For any $\epsilon>0$, all but finitely many $E_j$ are at most $M+\epsilon$. The exceptional terms contribute $o(1)$ to $D_k$ and $\sum_{h\ge1}3^{-h}=1/2$, so $\limsup D_k\le M/24$. At $q=3^k$, the same counting argument as in Section~4 gives $A(q^2)/q=9/2-D_k+o(1)$. Indeed, at height one the mass in the current cycle is $1/2$ for $U$ and $5/9$ for $V$. For $m\le2$ this yields $C(A)\ge9/2-2\alpha/24=B$.

It remains to treat $m=3$. We may assume $M>2\alpha$ since the other case follows at height one. Take a subsequence with $E_k\to M$ on which the parameters in decreasing order converge to $u\ge v\ge w$. We have $u\le\alpha$ and $v>\alpha/2$. At $z=4-s$ with $0\le s\le1$ the counting formula is
\[
 \frac{A(zq^2)}q=9-\frac32s-D_k-\frac{E_k}{12}
                 +\frac13\sum_{i=0}^2\min(s,e_{i,k})+o(1).
\]
Indeed the top length $s$ removes all of that length from digit zero and only the portion beyond each shortening from digits $2,4$. At the fixed value $s=v$ the sum tends to $2v+w$. Using $M=u+v+w$ and the upper bound on $\limsup D_k$ gives
\[
 C(A)\ge\frac{9-u/8-23v/24+5w/24}{\sqrt{4-v}}
       \ge\frac{9-\alpha/8-23v/24}{\sqrt{4-v}} .
\]
The last expression increases on $[0,\alpha]$ since its derivative has the sign of $9-\alpha/8-23/3+23v/24>0$. At $v=\alpha/2$ it already exceeds $B$, as
\[
       (9-\alpha/8-23\alpha/48)^2-(4-\alpha/2)B^2
       =123698813/230632272>0 .
\]
This proves Theorem~\ref{mixopt}. \hfill$\square$

\sub{Scope and verification.}The proof of optimality imposes no periodicity on the use of the two rules. It gives no lower bound for complements outside this family. The following section examines a change of scale that falls outside Theorem~\ref{mixopt}.

\begin{samepage}
\sub{Explicit error in Theorem~\ref{main}.}Each scale has at most $17$ progressions (seven per $U$ center and three for $V$). At a real cutoff, each count differs from its length divided by its step by at most one. Replacing $X-i$ by $X$ adds at most two terms per center and scale. The scale $1$ has at most $12$ entries before duplicates are removed. For $X=zq^2$, $q=3^k$ as in Section~4, no larger scale contributes. Replacing $(q-1)/2$ by $q/2$ costs less than three. Hence
\[
 |A(X)-qP(z)|\le 23(k+1)+15\le300\log(2X)\qquad(X\ge1).
\]
Indeed $q\le X$ for $k\ge1$, and $\log 3>1$, $\log 2>1/2$. This completes the proof of Theorem~\ref{main}. \hfill$\square$
\end{samepage}

\sub{Formal verification in Lean.}The supplement contains proofs in Lean~4.29.0 with Mathlib of all three numbered results. The proof of Theorem~\ref{main} verifies coverage for every $t\ge2$, the bound $A(X)\le B\sqrt X+300\log(2X)$ for every real $X\ge1$, the equality $C(A)=B$ and both inequalities $4/\pi\le C_*\le B$.

For Theorem~\ref{mixopt}, Lean verifies optimality under independent choices of profiles at every center and scale, including real parameters and arbitrary finite changes. The formal proof uses the two fixed heights $1$ and $440/117$ in place of the limiting median. For Proposition~\ref{last}, it verifies the lower bound on omissions with and without sparse additions, including the stronger estimate in Section~7.

The supplement's \texttt{ProofGuide.md} relates the formal statements to the paper. Lean's kernel replay checked all 30 modules. The numerical example at the end of Section~7 is checked separately.

\sub{Computational checks.}The supplement checks all eight endpoint comparisons with fractions. Direct enumeration gives $A(10^8)=43172$ and no omissions in $[2,10^8]$. A separate test follows the shifts of Section~3 for $327\le t\le10^8$ and uses $h=-7/9$ in $146$ cases.

\sub{Why change scale?}Replacing one family by two copies dilated by four halves each copy's normalized count at the corresponding cutoff. Odd roots become half-integers after division by two. For a half-integer $r$ and odd $p$, the quotient change $2rj+pj^2$ is even for every integer $j$, so the parity change in Section~3 fails. Section~7 examines whether moving offsets can restore coverage.
\section{Two moving offsets}
Fix one center $i$. Retain the rules of Section~2 at the other two centers. At each power $p$ of three, fix a set $M_p$ of offsets common to all targets and quotients at that scale. Replace the terms of center $i$ by positive integers of the form
\begin{equation}\label{move}
                 i+p(m+4d),\qquad m\in M_p,\qquad |M_p|\le2 .
\end{equation}
The offsets are integers with $\max_{m\in M_p}|m|=o(p)$, taking the maximum to be zero for an empty set. Allow every positive integer $d$ with $4/9<d/p\le4$ if $d$ is even. For odd positive integers $d$ allow $d/p\in[5/9,1]\cup[9/4,3]$. These permissions include both dilated copies of $U(e)$ for $0\le e\le1/2$ with arbitrary choices at every scale.

\begin{prop}\label{last}
Put $\delta=1/4096$. For every sufficiently large power $q$ of three the system \eqref{move}, even with all permitted terms, misses at least $\delta^2q^2/40$ targets in
\[
         i+[(16-24\delta)q^2,(16-16\delta)q^2].
\]
For each fixed $R\subseteq\Z_{>0}$ with $R(X)=o(\sqrt X)$, the same bound holds after adjoining $R$ for all sufficiently large $q$ depending on $R$.
\end{prop}

\begin{proof}
Consider targets $t=i+T$ in the stated interval with
\[
 T=r^2+qD,\qquad 0<r<\delta q,\quad 8\mid r,\qquad
 r^2\bmod9\in
 \begin{cases}
 \{4,7\}&i=0,1,\\
 \{1,4\}&i=2 .
 \end{cases}
\]
There are four such residue classes of $r$ modulo $72$. Distinct pairs $(r,D)$ give distinct targets since $r$ is the unique smaller unit root modulo $q$. At either other center $b$, $t-b$ is a nonsquare modulo nine. Hence only finitely many summands there need be considered. Scales $p\ge3q$ at $i$ are excluded since the lower endpoint for $p=3q$ is $16q^2-o(q^2)$ relative to $i$, and at $p\ge9q$ the lower endpoint is at least $p^2$ for large $q$.

\sub{At scale $q$.}A representing root is $|r+jq|$ with $|j|\le3$, since $\sqrt T<(4-2\delta)q$. Thus
\[
 D=m+4d+2rj+qj^2,\qquad
 \frac{d}{q}=\frac{T/q^2-(r/q+j)^2-m/q}{4}.
\]
For large $q$ we have $|m|/q\le\delta$. Writing $J=|j|\in\{1,3\}$, we have
\[
 \frac{16-25\delta-(J+\delta)^2}{4}
 \le\frac{d}{q}\le
 \frac{16-15\delta-(J-\delta)^2}{4}.
\]
For $J=1$ this height exceeds three. For $J=3$ it lies strictly between one and $9/4$. In either case $d$ must be even. Since $8\mid r$, the possible residues of $D$ modulo eight for each $m$ therefore lie in
\[
                  \{m,\ m+4,\ m+q\}.
\]
Indeed even $j$ give $qj^2\equiv0$ or $4\bmod8$, and odd $j$ give $qj^2\equiv q\bmod8$ with $4d\equiv0\bmod8$. Two offsets leave at least two residues free. Fix one free residue for $D$. For every allowed $r$ there are $\delta q+O(1)$ such $D$ in the target interval.

\begin{samepage}
\sub{Intermediate scales.}For $16\delta q\le p\le q/3$ every candidate root $n$ is congruent to $\pm r$ modulo $p$. Since $4q$ is a multiple of $p$ and $n<(4-2\delta)q$, we have $n\le4q-p+\delta q$. Consequently
\[
 T-n^2\ge(p-\delta q)(8q-p)-24\delta q^2
 \ge \left(\frac{15}{16}\frac{23}{3}-\frac32\right)pq>17p^2.
\]
The coefficient in parentheses is $91/16>17/3$ and $q\ge3p$. The lower bound therefore exceeds every allowed residual $p(m+4d)\le17p^2$ at scale $p$ for large $q$.
\end{samepage}

\sub{Small scales.}Choose a fixed $P_0\ge1024$ such that $|m|\le p$ at every $p\ge P_0$. At a scale $P_0\le p<16\delta q$ the residual is positive and at most $17p^2$. Hence $n$ lies between $\sqrt{(16-24\delta)q^2-17p^2}$ and $4q$, an interval of length at most $4\delta q$. Indeed the lower endpoint exceeds $3q$ and $24+17\cdot256\delta<28$. For a fixed $r$ there are at most $2(1+4\delta q/p)$ roots in the two classes modulo $p$. For each root the spacing $8q$ of the targets leaves at most $1+17p^2/(8q)$ choices of $D$.

Summing over powers $p$ in this range gives at most
\[
 \sum_p 2(1+4\delta q/p)(1+17p^2/(8q))
 \le O(\log q)+\frac{12\delta q}{P_0}+1632\delta^2 q
 <\frac{\delta q}{2}
\]
choices for large $q$. Here $\sum 1/p\le3/(2P_0)$, $\sum p\le24\delta q$ and $\sum p^2\le288\delta^2 q^2$. The two terms in $\delta^2q$ have coefficients $(17/4)288=1224$ and $17\cdot24=408$. Both offsets are counted together since only the enclosing interval for the residual is used.

There are $\delta q/18+O(1)$ possible $r$. Thus at least $\delta^2q^2/36-O(q)$ targets remain before using finitely many fixed summands. Each summand accounts for at most $4q+1$ targets, since $0\le n\le4q$. The fixed summands therefore cover $O(q)$ targets. For any such $R$, the additional $R(16q^2+i)=o(q)$ summands cover $o(q^2)$ targets. Thus at least $\delta^2q^2/36-o(q^2)$ remain uncovered. Since $1/36>1/40$, this proves both assertions.
\end{proof}

\sub{A stronger estimate.}The formal proof in the supplement gives at least $\delta^2q^2/25$ omissions even if $|m|\le p/4096$ for all sufficiently large $p$. It uses the gap between $q/243$ and $q/729$ in the sequence of scales. The proof guide details the count.

\sub{An example where counting is misleading.}Take $U(\alpha)$ and $V(1)$ at the two unchanged centers. At the third use exactly the two dilated copies of $U(\alpha)$ in \eqref{move}, with $M_{3^k}=\{0,2\}$ for even $k$ and $\{4,6\}$ for odd $k$. The two copies are disjoint within a scale modulo $4p$, and shifts of size $O(p)$ affect the counts by only $O(1)$ per scale, including adjacent overlaps, since consecutive entries in each copy are at least $p$ apart.

For $F=U(\alpha),V(1)$ let $L_F$ denote its mass from Section~4. Set $P_F(z)=L_F(4)/2+L_F(z)$ on $[4/9,4]$ and extend by $P_F(9z)=3P_F(z)$, consistently since $P_F(4)=3P_F(4/9)$. Write the two functions as $P_U,P_V$. The limiting normalized count at height $z$ is
\[
            \frac{P_U(z)+P_V(z)+2P_U(z/4)}{\sqrt z}.
\]
Checking the breakpoints from Section~4 and their fourfold dilates, reduced by powers of nine, gives the maximum at $z=1760/1053$, with value
\[
              \sqrt{327284281/16679520}=4.4296641443\ldots .
\]
Proposition~\ref{last} shows why this smaller number gives no upper bound for $C_*$. 
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}